\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\eps}{\varepsilon}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cP}{\mathcal P}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\dist}{dist}

\title[Prime divisors of shifted factorials]
  {Distinct prime divisors of polynomially shifted factorials}
\author{convariance}
\date{12 December 2026}

\begin{document}

\begin{abstract}
Fix a nonzero polynomial $f\in\Z[X]$. For each large $N$, we can
assign distinct primes $p_n>N$ dividing $n!+f(n)$ to all but $o_f(N)$
of the first $N$ positive integers. The key step rules out short
multiplicative relations among the ratios $1+f(n)/n!$ on a large set
of indices. A phase on the indices isolates a single Taylor order
between two rational truncations of a logarithmic identity.
For $0<c<1$, the largest prime factor exceeds $cn\log n$ on a set of
lower density at least $1-c$. We also count primes admitting three
consecutive intervals of length at least two, each with product
congruent to one.
\end{abstract}
\maketitle

\section{Results and proof strategy}

Fix $f\in\Z[X]\setminus\{0\}$ and choose a positive integer $n_0$ so
that $f(n)\ne0$ and $M_n=n!+f(n)>1$ for all $n\ge n_0$.
Such a choice is possible since a nonzero polynomial has finitely
many roots and $|f(n)|/n!\to0$. For an integer $N\ge n_0$, put
$I_N=\{n_0,\ldots,N\}$. For $S\subseteq I_N$ let
\[
 \cP_N(S)=\{p>N:\ p\text{ is prime and }p\mid M_n
                         \text{ for some }n\in S\}.
\]
Write $P^+(m)$ for the largest prime factor of an integer $m>1$.
All logarithms are natural. Including $n=0$ when admissible changes
the matching deficiency by at most one. The density statements
concern positive indices.

\begin{theorem}[Uniform bound and matching]\label{thm:main}
For each fixed $f$ as above,
\begin{equation}\label{eq:def}
 \Delta_f(N):=\max_{S\subseteq I_N}\bigl(|S|-|\cP_N(S)|\bigr)
       =o_f(N).
\end{equation}
For each $N$ there is a subset $J_N\subseteq I_N$ with
$|I_N\setminus J_N|\le\Delta_f(N)$ and an injection $n\mapsto p_n$
on $J_N$ into the primes such that $p_n>N$ and $p_n\mid M_n$.
\end{theorem}

The maximum includes the empty set. A single assignment for $N$
works on the intersection of $J_N$ with every $S$, even when $S$
is selected using the factorisations. The assignment can change
with $N$.

\begin{corollary}[Largest prime factors]\label{cor:density}
For every fixed $0<c<1$,
\[
 \liminf_{N\to\infty}
 \frac{\#\{n\in I_N:P^+(M_n)>cn\log n\}}{N}\ge 1-c.
\]
In particular, unconditionally,
\[
 \limsup_{n\to\infty}\frac{P^+(n!+f(n))}{n\log n}\ge1.
\]
\end{corollary}

For $f=-1$ the distinctness of the assigned primes has a further
use. If $n\ge5$ is odd and $p_n>4N+3$, Wilson's theorem gives four
distinct indices with factorials congruent to one modulo $p_n$.
Section~\ref{sec:applications} obtains
at least $(1/2-o(1))\log x/\log\log x$ distinct primes up to $x$
giving three consecutive intervals as in Erd\H{o}s problem \#1056.

\subsection*{Proof strategy}
Set
\[
 x_n=\frac{f(n)}{n!},\qquad R_n=1+x_n=\frac{M_n}{n!}.
\]
Dividing by $n!$ preserves every prime valuation above $N$.
It also brings $R_n$ close to one. We exploit both facts.

First imagine that the products of the $R_n$ with exponents from
$0$ to $N^K$ are all distinct on a set of $s$ indices. Their number
is at least $N^{Ks}$. Primes up to $N$ account for only $\exp(O(N))$
possible valuation vectors for fixed $K$. If there are $d\le N$
larger primes, their exponents have a common bound on their
\emph{sum}. Counting the vectors with this bound gives at most
$N^{(K+1)d}\exp(O(N))$ choices. Thus the shortfall $s-d$ is at
most $N/(K+1)+O_{K,f}(N/\log N)$.

Why should the products be distinct? A collision would yield
$\sum e_n\log(1+x_n)=0$ with $|e_n|\le N^K$. The first-order terms
alone need not dominate at this height. Instead we isolate a high
order $q$, for which successive $|x_n|^q$ decrease fast enough.
In the Taylor series, assign the term $(-1)^{k+1}x_n^k/k$ the
\emph{level} $kn$. For fixed $\eps>0$ and $\eps N\le n\le N$,
two estimates explain this choice.
\[
 (n!)^k\mid (kn)!,
 \qquad
 |x_n|^k\le \exp\bigl(-kn(\log N-O_{\eps}(1))\bigr).
\]
The first fact controls a common denominator up to any given level.
The second makes the tail beyond a sufficiently wide gap smaller
than the reciprocal of that denominator. Hence a partial sum ending
at such a gap must vanish exactly.

We arrange two gaps with only terms of order $q$ between them.
A phase singles out an index in the support of the relation. The
neighbouring points of a fixed grid supply the two gaps around it.
Indices near the grid points are removed \emph{before} the relation
is known.
This order of choices gives the uniformity in~\eqref{eq:def}.

\subsection*{Earlier bounds}
For the same class of polynomials, Luca and Shparlinski
\cite[Theorem~1]{LS} obtained
$\limsup P^+(M_n)/n\ge5/2$. Lai \cite[Theorem~1.1]{Lai} obtained
$1+9\log 2$ in place of $5/2$, with positive lower density at
every smaller constant. For $f=1$, Murty and Wong
\cite[Theorem~5]{MW} obtained a lower bound of order $n\log n$
with leading constant one under the $abc$ conjecture.
Corollary~\ref{cor:density} reaches this scale unconditionally along
a subsequence. The distinction between a subsequence and a bound for
every sufficiently large $n$ matters for problem \#977.

\section{Isolating a Taylor order}\label{sec:isolation}

Fix an integer $K\ge1$ and $0<\eps<1/10$. Choose the least prime
$q$ satisfying the inequality below and define $H$ by
\[
 q>\max\{10/\eps,3K+9\},\qquad
 H=\lceil 3q/\eps\rceil.
\]
Then $q<H<q^2$, since $H\le 3q/\eps+1<3q^2/10+1$.
We choose $q,H$ and the constants $\tau,\lambda,c_0,J$ below once
for each $(\eps,K)$, independently of $N$.

\begin{lemma}[A phase for the order $q$]\label{lem:phase}
There exist real numbers $\tau>0$ and $0<\lambda<\eps/4$ such that
\begin{equation}\label{eq:phase}
 2\lambda<\{\tau\log(q/k)\}<\eps/2
      \qquad(1\le k\le H,\ k\ne q).
\end{equation}
Here $\{y\}=y-\lfloor y\rfloor$.
\end{lemma}

\begin{proof}
Put $\delta=\eps/(20\log(2H))$. For each prime $p\le H$ prescribe
the real number $\theta_p=-\delta\log p$, adding $\eps/4$ at $p=q$.
Extend additively by $\theta(k)=\sum_{p\le H}v_p(k)\theta_p$ for
$1\le k\le H$, where $v_p$ denotes the prime valuation. For
$k\ne q$ in this range,
\[
 \theta(q)-\theta(k)=
 \begin{cases}
  \eps/4-\delta\log(q/k),&q\nmid k,\\
  \delta\log j,& k=qj,\quad j\ge2 .
 \end{cases}
\]
In the first case $|\delta\log(q/k)|<\eps/20$.
In the second, $q\nmid j$ because $k<q^2$, and the difference
belongs to $[\delta\log 2,\eps/20)$. In particular every required
difference lies strictly in $(0,\eps/2)$.
The restriction $H<q^2$ matters. At $k=q^2$ and $k=1$ the two
logarithms in~\eqref{eq:phase} would be negatives of each other.

To approximate these phases modulo one, let $t$ run over the
positive reals. For a nonzero integer vector $(h_p)_{p\le H}$ indexed
by primes, unique factorisation gives $\omega=\sum h_p\log p\ne0$.
Hence
\[
 \frac{1}{T}\int_0^T \exp(2\pi i t\omega)\,dt\longrightarrow0 .
\]
By uniform approximation by trigonometric polynomials, the time
average of any continuous function of $(t\log p\bmod 1)_{p\le H}$
tends to its integral against normalised measure on the torus.
Testing a nonnegative continuous function supported in a given open
box and having positive integral shows that the flow visits that box.

There are only finitely many differences with $k\ne q$. Each is an
integer linear combination of the prime phases modulo one. Choose
$\lambda$ less than a quarter of their minimum, then take a box
about $(\theta_p\bmod 1)$ so small that all the differences stay in
$(2\lambda,\eps/2)$. A visiting time $\tau$ gives~\eqref{eq:phase}.
\end{proof}

Put $L=\log N$ and $w=N/\sqrt L$. We call a pair $(n,k)$
\emph{active for $A$} if $n\in A$ and $k$ is any positive integer.
The set $A$ will eventually be the support of a relation.

\begin{lemma}[An interval of levels with two gaps]\label{lem:band}
For all sufficiently large $N$ there is a set
$U\subseteq I_N\cap[\eps N,N]$ with
\begin{equation}\label{eq:discard}
 |I_N\setminus U|\le 2\eps N+O_{\eps,K}(N/\sqrt L).
\end{equation}
For every nonempty $A\subseteq U$ there are $0\le a<b\le N$ with
$A\cap(a,b)\ne\varnothing$ and the following properties.
\begin{enumerate}
\item Every active pair with $qa-qw\le kn\le qb+qw$ has $k=q$.
\item For $u=qa$ and for $u=qb$, every active pair has $|kn-u|>qw$.
\end{enumerate}
\end{lemma}

\begin{proof}
Take $\tau,\lambda$ from Lemma~\ref{lem:phase} and set
\[
 c_0=\min\{\eps/20,\lambda q\eps/(4\tau)\}.
\]
For $\eps N\le n,m\le N$ and \emph{any} integer $k\ge1$,
the condition $|kn-qm|\le c_0N$ implies
\[
 k\le(q+c_0)/\eps\le H,\qquad
 \left|\frac{kn}{qm}-1\right|\le\frac{c_0}{q\eps}<\frac12 .
\]
Since $|\log(1+y)|\le2|y|$ for $|y|\le1/2$, it also gives
\begin{equation}\label{eq:perturb}
 |\tau\log(kn/(qm))|\le 2\tau c_0/(q\eps)\le\lambda .
\end{equation}

\smallskip
\noindent\emph{Choose the indices.}
Discard $n<\eps N$. For $\beta\in[0,1)$ define
\[
 \phi(n)=\{\tau\log(n/N)+\beta\}.
\]
For each remaining $n$, the set of $\beta$ giving $\phi(n)>1-\eps$
has measure $\eps$. Hence some $\beta$, possibly depending on $N$,
leaves at most $\eps N$ indices above this threshold. Discard them.
Choose an integer $J>3q/c_0$ independent of $N$ and form the grid
$G=\{jN/J:0\le j\le J\}$. Discard every index with
$\dist(n,G)\le w$, including equality. These final deletions number
at most $(J+1)(2w+1)$. This proves~\eqref{eq:discard} for the
surviving set $U$.

\smallskip
\noindent\emph{Locate the interval for a given support.}
Choose $m\in A$ maximising $\phi(m)$. If an active pair satisfies
$|kn-qm|\le c_0N$ and $k\ne q$, then
\[
 \phi(n)\equiv\phi(m)+
 \underbrace{\{\tau\log(q/k)\}+\tau\log(kn/(qm))}_{h}
 \pmod 1 .
\]
By~\eqref{eq:phase} and~\eqref{eq:perturb},
$\lambda<h<\eps/2+\lambda<\eps$. Since $\phi(m)\le1-\eps$,
we have $\phi(n)=\phi(m)+h>\phi(m)$, a contradiction.
Thus every active level within $c_0N$ of $qm$ has order $q$.

Let $a,b$ be the consecutive grid points with $a<m<b$.
Every level in $[qa-qw,qb+qw]$ differs from $qm$ by at most
$qN/J+qw<c_0N$ for large $N$. This proves the first assertion.
An active level within $qw$ of either endpoint $qa,qb$ would now
have $k=q$, putting $n$ within $w$ of a grid point. This proves
the second assertion.
\end{proof}

\section{Exact truncation and multiplicative relations}

The next lemma explains why a gap \emph{after} a cutoff makes the
sum through that cutoff exactly zero. We will use it twice.

\begin{lemma}[Vanishing at a gap]\label{lem:gap}
Suppose $N$ is sufficiently large, $A\subseteq I_N\cap[\eps N,N]$,
and $e_n\in\Z$, $|e_n|\le N^K$, satisfy
\begin{equation}\label{eq:full}
 0=\sum_{n\in A}e_n\log R_n
   =\sum_{n\in A}e_n\sum_{k\ge1}\frac{(-1)^{k+1}x_n^k}{k}.
\end{equation}
Let $0\le u\le qN$ be real. If no active level lies in $(u,u+qw]$,
then
\[
 F(u):=\sum_{n\in A}e_n
       \sum_{1\le k\le u/n}\frac{(-1)^{k+1}x_n^k}{k}=0.
\]
\end{lemma}

\begin{proof}
For $n\ge\eps N$ we have $\log|f(n)|\le n$ once $N$ is large.
Using $\log(n!)\ge n\log n-n$, put $B=2+\log(1/\eps)$ and obtain
\begin{equation}\label{eq:base}
 |x_n|\le \exp\bigl(-n(L-B)\bigr)\le\tfrac12 .
\end{equation}
This justifies the absolutely convergent expansions in~\eqref{eq:full}
for either sign of $f(n)$.

\smallskip
\noindent\emph{One denominator for the entire partial sum.}
Write $C_H=\lcm(1,\ldots,H)$ and
$D_u=\lfloor u\rfloor!\,C_H$. If $kn\le u$, then
$k\le q/\eps\le H$. The multinomial coefficient
$(kn)!/(n!)^k$ is integral, so
\[
 \frac{D_u}{k(n!)^k}
   =\frac{C_H}{k}\,
     \frac{\lfloor u\rfloor!}{(kn)!}\,
     \frac{(kn)!}{(n!)^k}\in\Z.
\]
As $e_n$ and $f(n)$ are integers, $D_uF(u)\in\Z$. We have
\begin{equation}\label{eq:den}
 D_u\le C_H(qN)^u .
\end{equation}

\smallskip
\noindent\emph{The whole omitted tail.}
For each $n\in A$ the first omitted order is $k_n=\lfloor u/n\rfloor+1$,
even when the inner partial sum is empty. By the gap hypothesis,
$k_n n>u+qw$. Summing a geometric series and using~\eqref{eq:base},
\[
 \sum_{k\ge k_n}\frac{|x_n|^k}{k}
 \le 2|x_n|^{k_n}
 \le 2\exp\bigl(-(u+qw)(L-B)\bigr).
\]
The partial sum equals the negative of the tail. Using $|A|\le N$,
$|e_n|\le N^K$ and~\eqref{eq:den} gives
\begin{align*}
 |D_uF(u)|
 &\le 2C_H N^{K+1}
       \exp\bigl(-qwL+u\log q+B(u+qw)\bigr)\\
 &\le \exp\bigl(-qN\sqrt L+O_{f,\eps,K}(N)\bigr)<1 .
\end{align*}
This holds uniformly in $u$, since $u\le qN$ and $q,H$ are fixed.
The integer $D_uF(u)$ must be zero.
\end{proof}

\begin{proposition}[Relations of bounded height]\label{prop:relation}
For the set $U$ of Lemma~\ref{lem:band} and all sufficiently large $N$,
\[
 \prod_{n\in U} R_n^{e_n}=1,\qquad
 e_n\in\Z,\quad |e_n|\le N^K
 \quad\Longrightarrow\quad e_n=0\quad(n\in U).
\]
\end{proposition}

\begin{proof}
Suppose the support $A=\{n\in U:e_n\ne0\}$ is nonempty.
Since $R_n>0$, taking real logarithms gives~\eqref{eq:full}.
Apply Lemma~\ref{lem:band} to $A$ and then Lemma~\ref{lem:gap} at
$u=qa$ and $u=qb$. We have $F(qa)=F(qb)=0$. In the difference
only order $q$ occurs, and neither endpoint is an active level.
Consequently
\begin{equation}\label{eq:isolated}
 0=(-1)^{q+1}q\bigl(F(qb)-F(qa)\bigr)
   =\sum_{n\in A\cap(a,b)}e_n x_n^q .
\end{equation}

Let $r$ be the least member of $A\cap(a,b)$. For all integers
$\eps N\le n<N$, including those discarded from $U$,
\[
 \frac{|x_{n+1}|}{|x_n|}
 =\frac{|f(n+1)|}{(n+1)|f(n)|}
 =\frac{1+O_f(1/n)}{n+1}<N^{-1/2}
\]
for large $N$, by the leading term of $f$. Divide~\eqref{eq:isolated}
by $x_r^q\ne0$. The first coefficient has modulus at least one,
whereas the sum of the moduli of all later terms is at most
$N^{K+1-q/2}<1$, since $q>3K+9$. This is impossible.
\end{proof}

\section{Counting primes and finding a matching}

\begin{lemma}[Counting valuation vectors]\label{lem:count}
For every $S\subseteq I_N$ let $s=|S\cap U|$ and
$d=|\cP_N(S)|$. If $d\le N$, then uniformly in $S$,
\begin{equation}\label{eq:count}
 KsL\le (K+1)dL+O_{K,f}(N).
\end{equation}
\end{lemma}

\begin{proof}
Consider the positive rationals
\[
 Y(\mathbf b)=\prod_{n\in S\cap U}R_n^{b_n},
 \qquad b_n\in\{0,1,\ldots,N^K\}.
\]
Two equal products give a relation with exponents $b_n-b'_n$ of
modulus at most $N^K$, extended by zero to $U$. By
Proposition~\ref{prop:relation} there are exactly $(N^K+1)^s$
products. Each is determined by its signed prime valuations.

Since $M_n\le N!+O_f(N^{\deg f})$, we have
$\log M_n=O_f(NL)$ uniformly on $I_N$. For $p\le N$ this gives
\[
 |v_p(Y)|\le \frac{N^K}{\log 2}
       \sum_{n\in S\cap U}\bigl(\log M_n+\log(n!)\bigr)
       \ll_f N^{K+2}L .
\]
Each such coordinate has $\exp(O_{K,f}(L))$ possibilities, so
together they give at most $\exp(O_{K,f}(N))$ choices by
$\pi(N)=O(N/L)$, where $\pi(y)$ counts primes up to $y$.

For $p>N$ we have $v_p(n!)=0$. The coordinates are nonnegative,
vanish outside $\cP_N(S)$, and satisfy
\[
 \sum_{p>N}v_p(Y)
 \le \frac{N^K}{L}\sum_{n\in S\cap U}\log M_n
 \le C_f N^{K+2}
\]
with $C_f\ge1$. Put $T=\lfloor C_f N^{K+2}\rfloor$. Adding a slack
coordinate to make the sum $T$ gives at most $\binom{T+d}{d}$
vectors. If $1\le d\le N$, then
\begin{align*}
 \log\binom{T+d}{d}
 &\le d\log\frac{\mathrm e(T+d)}{d}\\
 &\le (K+1)dL+d\log(N/d)+O_f(d)\\
 &\le (K+1)dL+O_f(N),
\end{align*}
since $d\log(N/d)\le N/\mathrm e$. For $d=0$ there is just one
vector. Comparing the resulting upper bound with $(N^K+1)^s\ge
N^{Ks}$ proves~\eqref{eq:count}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $d>N$, then $|S|-d<0$. Otherwise Lemma~\ref{lem:count} gives
\begin{align*}
 |S|-d
 &\le |S\setminus U|+\frac{s}{K+1}+O_{K,f}(N/L)\\
 &\le 2\eps N+\frac{N}{K+1}
             +O_{f,\eps,K}(N/\sqrt L).
\end{align*}
The same $U$ and the same error bound work for all $S$. Taking the
maximum first and then the upper limit yields
\[
 0\le \limsup_{N\to\infty}\frac{\Delta_f(N)}{N}
   \le 2\eps+\frac{1}{K+1}.
\]
This holds for every fixed pair $(\eps,K)$, so the left-hand side
is zero. No uniformity in the auxiliary parameters is needed.

Form the finite bipartite graph with left side $I_N$ and right side
$\cP_N(I_N)$, joining $n$ to $p$ when $p\mid M_n$. Adjoin
$\Delta_f(N)$ extra right vertices, each joined to every left
vertex. Each nonempty $S$ now has $|\cP_N(S)|+\Delta_f(N)\ge |S|$
neighbours. Hall's marriage theorem gives a matching covering $I_N$.
Deleting the extra vertices leaves at most $\Delta_f(N)$ indices
unmatched.
\end{proof}

\section{Consequences for large factors and consecutive intervals}
\label{sec:applications}

\begin{proof}[Proof of Corollary~\ref{cor:density}]
Fix $0<c<1$ and put $S_c=\{n\in I_N:P^+(M_n)\le cn\log n\}$.
Since $n\log n$ is increasing for $n\ge1$, every member of
$\cP_N(S_c)$ is at most $cN\log N$. Theorem~\ref{thm:main} and the
prime number theorem give
\[
 |S_c|\le \pi(cN\log N)+\Delta_f(N)=(c+o(1))N .
\]
Here $\log(cN\log N)\sim\log N$ for fixed $c$. Taking complements
proves the density bound. For every $c<1$ sufficiently close to
one, the lower bound $1-c$ is positive, so the indicated ratio
exceeds $c$ infinitely often. Letting $c$ tend to one proves the
limsup assertion.
\end{proof}

\subsection*{The factorial variant of Erd\H{o}s problem \#977}
The main question in \cite{B977} concerns $P^+(2^n-1)/n$ and was
settled by Stewart \cite{Stewart}. The related factorial question
\cite{Erdos,B977} asks whether $P^+(n!+1)/n\to\infty$.
For each fixed $A>0$ our result gives
\[
 \#\{n\in I_N:P^+(M_n)\le An\}=o_{f,A}(N).
\]
Indeed, for each fixed $0<c<1$ we have $A<c\log n$ eventually,
so the upper density on the left is at most $c$. Now let $c$
decrease to zero. For $f=1$ this gives divergence in natural
density. It leaves open the possibility of infinitely many
exceptions to a fixed linear bound, so the pointwise factorial
question remains unresolved by this argument.

\subsection*{Three intervals in Erd\H{o}s problem \#1056}
Problem \#1056 \cite{B1056,Guy} asks for an arbitrary number $k$
of consecutive intervals with product one modulo a common prime.
We count primes for $k=3$ with the extra requirement that each
interval have length at least two. In particular the singleton
$\{1\}$ is excluded. Let $T_3(x)$ count the primes $p\le x$ for
which there exist integers
\[
 1=t_0<t_1<t_2<t_3=p-2
\]
such that for $i=1,2,3$,
\[
 t_i-t_{i-1}\ge2,\qquad
 \prod_{j=t_{i-1}+1}^{t_i}j\equiv1\pmod p .
\]
The intervals partition $\{2,\ldots,p-2\}$.
Agust\'in-Aquino and Hern\'andez Santiago \cite{AH} established
the qualitative infinitude of primes with four distinct factorials
congruent to one. We use the same Wilson symmetry and count
distinct primes by Theorem~\ref{thm:main}.

\begin{corollary}[Counting primes for three intervals]\label{cor:three}
As $N\to\infty$ and $x\to\infty$, respectively,
\[
 T_3(N!)\ge \tfrac12 N-o(N),\qquad
 T_3(x)\ge\left(\tfrac12-o(1)\right)\frac{\log x}{\log\log x}.
\]
\end{corollary}

\begin{proof}
Apply the matching with $f=-1$ and $n_0=3$. Keep only odd
$n\ge5$, then discard matches with $p_n\le4N+3$. Distinctness
makes the cost of the latter step at most $\pi(4N+3)=o(N)$.
At least $N/2-o(N)$ different primes remain, each satisfying
\[
 4N+3<p=p_n\le n!-1<N!,\qquad n!\equiv1\pmod p .
\]
Wilson's theorem gives $(p-2)!\equiv1\pmod p$ and
\[
 -1\equiv(p-1)!\equiv (p-1-n)!\,(-1)^n n!\pmod p .
\]
Since $n$ is odd, $(p-1-n)!\equiv1\pmod p$.
Thus all four cuts
\[
 1,\quad n,\quad p-1-n,\quad p-2
\]
have factorial congruent to one. The successive differences are
$n-1,p-1-2n,n-1$, all at least four. Taking ratios of neighbouring
factorials gives the three desired products.

For a general $x$, take the largest integer $N$ with $N!\le x$.
Then $\log(N!)\le\log x<\log(N!)+\log(N+1)$, so Stirling's formula
gives $\log x\sim N\log N$ and $N\sim\log x/\log\log x$.
Use $T_3(x)\ge T_3(N!)$.
\end{proof}

The matching counts distinct primes. The unbounded-$k$ problem
requires arbitrarily many adjacent intervals for a common prime,
and remains open.

\section*{Provenance and use of AI}
This preprint develops the argument in the public GitHub note
\cite{v1}. OpenAI Codex contributed to the discovery of the
argument, its mathematical derivation, proof checking, and the
writing and revision of the manuscript. The manuscript awaits external peer review. The literature comparison
covers the cited sources. Priority has yet to be established.


\begin{thebibliography}{10}

\bibitem{AH}
O.~A. Agust\'in-Aquino and J. Hern\'andez Santiago,
\emph{Infinite tetrads of congruent factorials}, manuscript,
\href{https://github.com/octavioalberto/tetrads/blob/main/tetrads.tex}{Manuscript source}.

\bibitem{B977}
T.~F. Bloom, \emph{Erd\H{o}s problem \#977},
\texttt{https://www.erdosproblems.com/977}.

\bibitem{B1056}
T.~F. Bloom, \emph{Erd\H{o}s problem \#1056},
\texttt{https://www.erdosproblems.com/1056}.

\bibitem{v1}
convarianceco-create,
\emph{Distinct prime divisors of polynomially shifted factorials},
GitHub research note, v1.0.0, 12 December 2026.
\href{https://github.com/convarianceco-create/erdos-1056-shifted-factorials/releases/tag/v1.0.0}{Versioned GitHub release}.

\bibitem{Erdos}
P. Erd\H{o}s, \emph{Some recent advances and current problems in
number theory}, in \emph{Lectures on Modern Mathematics}, vol.~III,
Wiley, New York, 1965, 196--244.

\bibitem{Guy}
R.~K. Guy, \emph{Unsolved Problems in Number Theory}, 3rd ed.,
Springer, New York, 2004, Problem A15.

\bibitem{Lai}
L. Lai, \emph{On the largest prime divisor of $n!+1$},
Bull. Aust. Math. Soc. \textbf{113} (2026), 390--403.
\texttt{https://doi.org/10.1017/S0004972725100543}.

\bibitem{LS}
F. Luca and I.~E. Shparlinski, \emph{Prime divisors of shifted
factorials}, Bull. London Math. Soc. \textbf{37} (2005), 809--817.
\texttt{https://doi.org/10.1112/S0024609305004923}.

\bibitem{MW}
M. Ram Murty and S. Wong,
\emph{The ABC conjecture and prime divisors of the Lucas and
Lehmer sequences}, in \emph{Number Theory for the Millennium},
vol.~III, A.~K. Peters, Natick, MA, 2002, 43--54.

\bibitem{Stewart}
C.~L. Stewart, \emph{On divisors of Lucas and Lehmer numbers},
Acta Math. \textbf{211} (2013), 291--314.
\texttt{https://doi.org/10.1007/s11511-013-0105-y}.

\end{thebibliography}
\end{document}